\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,hyperref}
\definecolor{link}{RGB}{0,0,145}
\definecolor{curve}{RGB}{21,58,104}
\definecolor{axis}{RGB}{77,83,94}
\definecolor{newpoint}{RGB}{160,52,5}
\hypersetup{hypertexnames=false,unicode=true,colorlinks=true,allcolors=link,
 pdfauthor={Zhongshu Li},
 pdftitle={Zero-Dimensional Perfect Preimages of Locally Compact, Locally Metrizable Spaces},
 pdfsubject={General topology and set-theoretic topology},
 pdfkeywords={perfect maps, local metrizability, zero-dimensional spaces, irreducible maps, Kurepa families, Nyikos, Lean 4},
 pdflang={en},bookmarksopen=true,bookmarksnumbered=true}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Hd}[1]{\par\medskip\noindent\textbf{#1}\quad}
\newcommand{\F}{\mathcal F}
\newcommand{\B}{\mathcal B}
\newcommand{\tr}{\mathbin{\upharpoonright}}
\newcommand{\intr}{\operatorname{int}}
\newcommand{\cl}[1]{\overline{#1}}
\newcommand{\cc}{\mathfrak c}
\newcommand{\zero}{\mathbf 0}
\newcommand{\refn}[1]{\unskip\nobreak\hspace{.06em}\textsuperscript{\normalfont\scriptsize\hyperlink{ref#1}{[#1]}}}
\newcommand{\repo}{https://github.com/CARL-JOSEPH-LEE/nyikos-perfect-maps}
\newcommand{\rev}{\repo/blob/03a59973828dddda5fb5c6fc4822fbf20160798e}
\newcommand{\firstrev}{\repo/blob/f5192e79a37fc1151762f7a7de347260b321ac49}
\newcommand{\mainrev}{\repo/blob/aece7f40e56e88c7a7a15d3d0a42d5f5b93345ae}
\newcommand{\atlas}[2]{\href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/75d1b804b6b11b9fa51172a248d0631acd33d273/lean/Conjectures/BookProblems/BookProblem461.lean\#L#1}{#2}}
\newcommand{\lean}[2]{\href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/c1f7369eb91ebe2e8ee2c9668b741139049aa08a/lean/Conjectures/BookProblems/NyikosPerfectResolution.lean\#L#1}{#2}}
\newcommand{\supp}[4]{\href{#1/Paper/#2.lean\#L#3}{#4}}
\newcommand{\stated}[2]{\supp{\rev}{Statements}{#1}{#2}}
\newcommand{\nyikos}[2]{\href{https://people.math.sc.edu/nyikos/Ku.pdf\#page=#1}{#2}}
\newcommand{\chapter}[1]{\href{https://people.math.sc.edu/nyikos/1000.pdf\#page=7}{#1}}
\newcommand{\ak}{\texttt{@kamyururi}}
\newcommand{\gold}{\href{https://www.goldbach.tech/}{Our Goldbach Community}}
\begin{document}
\pdfbookmark[0]{Zero-Dimensional Perfect Preimages of Locally Compact, Locally Metrizable Spaces}{title}
\begin{center}
\vspace*{6pt}
{\fontsize{18}{22}\selectfont Zero-Dimensional Perfect Preimages of\\
Locally Compact, Locally Metrizable Spaces\par}
\vspace{10pt}
{\large\hypersetup{urlcolor=black}\href{https://orcid.org/0009-0000-8241-0182}{Zhongshu Li}\par}
\vspace{2pt}
{\normalsize\hypersetup{urlcolor=black}\gold\par}
\end{center}
\vspace{3pt}
\begin{abstract}
Every locally compact, locally metrizable Hausdorff space $X$ is the perfect image of a zero-dimensional, locally compact, locally metrizable space $Y$. We obtain an irreducible map with $|Y|=|X|$ and $w(Y)=w(X)$. If $X$ is $\omega$-bounded, so is $Y$. This answers both parts of Nyikos's Problem~8 in \emph{Generalized Kurepa and MAD Families and Topology}. We use a family of sets with only countably many distinct traces on each compact set. Taking the closure of the graph of the membership map allows several codes for a single point of $X$. We show that each nonzero limit code determines a unique point. We formalize the main theorem and the decoding formula in Lean~4.
\end{abstract}

\section{Introduction}\label{intro}
The binary expansions $(0.1000\ldots)_2$ and $(0.0111\ldots)_2$ represent the same point of the unit interval. Why keep both? Consider the continuous surjection from the Cantor space
\[
  \{0,1\}^{\mathbb N}\longrightarrow[0,1],\qquad
  (a_1,a_2,\ldots)\longmapsto\sum_{n=1}^{\infty}2^{-n}a_n .
\]
A compact subset mapping onto the interval must contain the unique expansions of all nondyadic points. These expansions are dense, so the subset must be the entire domain. Multiple codes are essential even in this elementary example.

Nyikos\refn{1} asks in \nyikos{11}{Problem~8} whether every locally compact, locally metrizable space admits a zero-dimensional perfect preimage that is again locally compact and locally metrizable. He also asks whether one can retain $\omega$-boundedness. We answer both questions in ZFC.

All spaces are Hausdorff. A space is \emph{zero-dimensional} if it has a base of clopen sets, and \emph{$\omega$-bounded} if every countable subset has compact closure. We write $w(X)$ for the least size of a base. A map is \emph{perfect} if it is continuous and closed and has compact fibers. A surjection is \emph{irreducible} if no proper closed subset of its domain maps onto the target.

\begin{theorem}\label{main}
Let $X$ be locally compact and locally metrizable. There are a zero-dimensional, locally compact, locally metrizable space $Y$ and an irreducible perfect surjection $f:Y\to X$ such that
\[
                  |Y|=|X| \qquad\text{and}\qquad w(Y)=w(X).
\]
If $X$ is $\omega$-bounded, then $Y$ is $\omega$-bounded.
\end{theorem}
\noindent For $\omega$-bounded spaces one can omit local compactness from the hypotheses, as we explain in Corollary~\ref{omega}.

\newpage
\Hd{Perfect images and local metrizability.}
Morita's theorem gives every metrizable space a zero-dimensional metrizable perfect preimage of the same weight.\refn{2} One may take the domain inside $D^{\mathbb N}$ for a discrete space $D$.\refn{3} Conversely, the Morita--Hanai--Stone theorem says that every perfect image of a metrizable space is metrizable.\refn{2}

A perfect map $f:Y\to X$ pulls compact sets back to compact sets. Let $D\subseteq X$ be compact and cover $f^{-1}(D)$ by open sets in $Y$. Each fiber over $D$ lies in a finite union $G$ of these sets. The open sets $X\setminus f[Y\setminus G]$ cover $D$, so finitely many such $G$ cover $f^{-1}(D)$. Thus Morita's theorem settles the locally compact metric case.

In 1960 Ponomarev\refn{4} constructed irreducible perfect maps from zero-dimensional spaces onto normal spaces. Arkhangel'skii's 1966 survey\refn{2} credits Ponomarev with the extension to completely regular targets, preserving weight. Van Mill and Woods\refn{5} use a Boolean algebra of regular closed sets forming a closed base. Each ultrafilter with nonempty intersection maps to the unique point of that intersection.

For a perfect surjection $f:Y\to X$ with $X$ locally compact, we can test local metrizability on compact preimages.
\[
  Y\text{ is locally metrizable}\quad\Longleftrightarrow\quad
  f^{-1}(D)\text{ is metrizable for every compact }D\subseteq X .
\]
Indeed, a compact locally metrizable space is covered by the interiors of finitely many compact metrizable neighborhoods, hence is second countable and metrizable. Conversely, take $D$ to be a compact neighborhood of $f(y)$. Section~\ref{example} shows that equal weights do not suffice, even for irreducible maps with at most two points per fiber.

\Hd{Kurepa families and the prescribed target.}
A \emph{cofinal Kurepa family} $\mathcal K$ consists of countably infinite sets. For every countable $A\subseteq\bigcup\mathcal K$, some member contains $A$ and there are at most countably many distinct sets $A\cap K$ with $K\in\mathcal K$. By Nyikos's \chapter{Theorem~3.2},\refn{6} the following are equivalent for every infinite cardinal $\kappa$.
\begin{itemize}
\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
\item There is a cofinal Kurepa family of cardinality $\kappa$.
\item There is a zero-dimensional, locally metrizable, $\omega$-bounded space of weight $\kappa$.
\end{itemize}
In \emph{Open Problems in Topology II} (Chapter~25, \chapter{Problem~7}), Nyikos asks whether one can drop zero-dimensionality in the second condition. The Lean proof of \atlas{909}{Problem~461} by \ak\ in \emph{Goldbach Proofs}\refn{7} answers this question affirmatively.

That question prescribes only the \emph{weight}. In \nyikos{11}{Problem~8} of his manuscript on generalized Kurepa families, Nyikos\refn{1} asks for a perfect map onto a prescribed \emph{space} $X$. The first part does not assume $\omega$-boundedness. In \nyikos{2}{Theorem~1.2, (a) $\Rightarrow$ (b)}, Nyikos takes a cofinal Kurepa family on an uncountable set and removes one point from the Stone space of the Boolean algebra it generates. Countability of traces yields local metrizability.

We combine two ingredients of the proof of Problem~461.\refn{7} Its reverse implication supplies a family of subsets of $X$ with countably many traces on each compact set. We apply the binary coding from the forward implication to this family. Retaining the point alongside its code gives a graph whose closure projects perfectly onto $X$.\refn{8} We show that the second projection is a homeomorphism onto the space of nonzero limit codes. Formula~\eqref{formula} recovers the point from the code alone.

\newpage
\section{Why global weight is insufficient}\label{example}

We give two irreducible perfect maps onto the same space. Their domains have the same weight and cardinality, but only one is locally metrizable.

Let $I=[0,1]$, let $A\subseteq(0,1)$ be dense, and give $2=\{0,1\}$ the discrete topology. To split the points of $A$, put
\[
 b(x)(a)=\mathbf 1_{[a,1]}(x),\qquad
 K_A=\cl{\{(x,b(x)):x\in I\}}\ \subseteq I\times 2^A .
\]
Write $\pi_A:K_A\to I$ for the first projection. Figure~\ref{fig:bit} shows one cut.

\begin{figure}[ht]
\centering
\small
\setlength{\unitlength}{1pt}
\newcommand{\stepgraph}{%
 \color{axis}\thinlines
 \put(12,12){\line(1,0){154}}\put(12,12){\line(0,1){54}}
 \put(7,19){\makebox(0,0)[r]{$0$}}\put(7,57){\makebox(0,0)[r]{$1$}}
 \put(19,3){\makebox(0,0){$0$}}\put(90,3){\makebox(0,0){$a$}}\put(161,3){\makebox(0,0){$1$}}
 \multiput(90,13)(0,4){11}{\line(0,1){1.6}}
 \color{curve}\linethickness{1.25pt}
 \put(19,19){\line(1,0){68.6}}\put(90,57){\line(1,0){71}}
 \put(19,19){\circle*{4}}\put(90,57){\circle*{4.5}}\put(161,57){\circle*{4}}}
\begin{picture}(398,85)
 \put(8,3){\begin{picture}(168,78)\stepgraph
  \linethickness{.7pt}\put(90,19){\circle{4.6}}
  \put(90,76){\makebox(0,0){\sffamily Original graph}}\end{picture}}
 \put(202,39){\makebox(0,0){\large$\longrightarrow$}}
 \put(221,3){\begin{picture}(168,78)\stepgraph
  \put(90,76){\makebox(0,0){\sffamily Graph closure}}
  \color{newpoint}\put(90,19){\circle*{5.6}}
  \put(98,25){\makebox(0,0)[l]{\sffamily\footnotesize Limit point}}\end{picture}}
\end{picture}
\par\smallskip
\parbox{.96\linewidth}{\refstepcounter{figure}\label{fig:bit}\small\textbf{Figure \thefigure.}
One coordinate at a cut $a$. At $x=a$ the original value is $1$. Closure adds the left-hand value $0$. With a dense set of cuts, the full code still determines $x$ uniquely.}
\end{figure}

For $(x,v)\in K_A$, the bit $v(a)$ is $0$ if $x<a$ and $1$ if $x>a$. At $x=a$, limits from the two sides give both values. Thus precisely the points of $A$ split. A cut between distinct base points separates their codes, so the second projection embeds the compact space $K_A$ in $2^A$. In particular $K_A$ is zero-dimensional.

To identify $K_A$ with the Kalenda compact\refn{9} described by Moors,\refn{10} order points by $x$, breaking ties by $v(x)$. Each open ray is the preimage of an open ray in $I$ or is specified by one bit. The order topology is Hausdorff, so compactness gives equality of the two topologies.

The map $\pi_A$ is perfect by compactness. Every nonempty open set contains a basic neighborhood of some $(x,b(x))$. Move $x$ slightly right, or left if $x=1$, preserving the finitely many specified bits and avoiding their cuts. The entire new fiber lies in the neighborhood. This proves irreducibility.

The embedding gives $w(K_A)\le |A|$. For the reverse inequality, the $|A|$ distinct clopen sets defined by $v(a)=1$ are finite unions of basic open sets by compactness.

Now let $\Omega=[0,\omega_1)$ have the order topology. Its initial segments $[0,\alpha]$ are compact, clopen and metrizable, and every countable subset is bounded. Intervals $(\beta,\alpha]$ together with $\{0\}$ form a clopen base. Since $\Omega$ has no countable dense set, $w(\Omega)=\aleph_1$. Form the product map
\[
      \pi_A\times\mathrm{id}_{\Omega}:K_A\times\Omega\longrightarrow I\times\Omega .
\]
It is closed since it factors as the closed embedding $(z,\alpha)\mapsto(z,\pi_A(z),\alpha)$ followed by projection along the compact factor $K_A$. The fibers are finite, and every nonempty open rectangle in the domain contains an entire fiber by the argument for $\pi_A$. Thus the map is perfect and irreducible.

Both products are locally compact. Every countable subset lies over some $[0,\alpha]$, so both are $\omega$-bounded. Choose $A$ first of size $\aleph_0$ and then of size $\aleph_1$. In both cases the domain is zero-dimensional and both spaces have weight $\aleph_1$ and cardinality $\cc=2^{\aleph_0}$. The compact preimage of $I\times\{0\}$ has weight $|A|$. For countable $A$ the domain is locally metrizable. For uncountable $A$ even this one compact preimage fails to be metrizable.

\section{Recovering the target from the codes}\label{codes}

For a family $\F$ of subsets of $X$ and a set $D\subseteq X$, write
\[
               \F\tr D=\{P\cap D:P\in\F\}.
\]
In Section~\ref{example}, every cut gave a different trace on $I$. Here we bound the number of distinct traces on each compact set, even when the family itself is uncountable.

\begin{lemma}[{\ak\refn{7}}]\label{atlas}
Let $X$ be locally compact and locally metrizable. There is a family $\F\subseteq\mathcal P(X)$ containing $\varnothing$ and closed under finite unions such that the following hold.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\item Each $P\in\F$ is contained in a compact subset of $X$.
\item If $K\subseteq W$ with $K$ compact and $W$ open, some $P\in\F$ satisfies $K\subseteq P\subseteq W$.
\item For each compact $D\subseteq X$, the family $\F\tr D$ is at most countable.
\end{enumerate}
\end{lemma}

We prove the lemma in Section~\ref{extension}. In Section~\ref{example} every cut misses the left endpoint, so $b(0)=\zero$. Here (ii) places each point in the interior of a member of $\F$, by taking $K$ to be a compact neighborhood.

To see why these conditions arise, suppose we already have a perfect map as in Theorem~\ref{main}. Take the images of all compact clopen subsets of $Y$. They satisfy (i) and (ii), since finitely many compact clopen sets inside $f^{-1}(W)$ cover $f^{-1}(K)$. For (iii), use
\[
                  f[C]\cap D=f[C\cap f^{-1}(D)].
\]
As $C$ ranges over compact clopen sets, $C\cap f^{-1}(D)$ ranges over clopen subsets of a compact metrizable space, so there are only countably many possibilities. For the converse construction we need no openness or closedness assumption on the members of $\F$.

\Hd{The graph.}
Fix $\F$ as in Lemma~\ref{atlas}. Define $e:X\to 2^\F$ by $e(x)(P)=\mathbf 1_P(x)$. This map need not be continuous. Take the closure
\begin{equation}\label{graph}
              \Gamma=\cl{\{(x,e(x)):x\in X\}}\subseteq X\times 2^\F .
\end{equation}
Write $p(x,v)=x$ and $q(x,v)=v$ on $\Gamma$. The first projection $p$ is a perfect surjection. The graph maps onto $X$, and projection along the compact factor $2^\F$ is closed. For compact $D\subseteq X$, $p^{-1}(D)$ is closed in the compact space $D\times 2^\F$.

If $\mathbf 1_P$ is constant on an open set $U$, then $v(P)$ has this value for all $(x,v)\in\Gamma$ with $x\in U$. Otherwise, specifying the opposite bit over $U$ would give an open neighborhood missing the graph. In particular,
\begin{equation}\label{bits}
       x\in\intr P\ \Longrightarrow\ v(P)=1\
       \Longrightarrow\ x\in\cl P \qquad ((x,v)\in\Gamma).
\end{equation}

\Hd{The nonzero codes.}
In the cube $2^\F$, let $\zero$ be the constant zero vector and put
\[
 S=\cl{e[X]}\setminus\{\zero\},\qquad
 H_P=\{v\in S:v(P)=1\}\quad(P\in\F).
\]
We call the elements of $\cl{e[X]}$ limit codes. The sets $H_P$ cover $S$ and are clopen in $\cl{e[X]}$.

\begin{proposition}\label{decode}
The second projection is a homeomorphism $q:\Gamma\to S$. Its inverse recovers the point of $X$ by the formula
\begin{equation}\label{formula}
          \bigl\{p(q^{-1}(v))\bigr\}
               =\bigcap_{\substack{P\in\F\\v(P)=1}}\cl P
                    \qquad (v\in S).
\end{equation}
\end{proposition}
\begin{proof}
Fix $(x,v)\in\Gamma$. For each open neighborhood $W$ of $x$, local compactness and Lemma~\ref{atlas}(ii) give a compact set $K$ and a member $P$ of $\F$ with
\[
           x\in\intr K\subseteq K\subseteq P\subseteq W.
\]
By~\eqref{bits}, $v(P)=1$. Thus $v$ is nonzero, and continuity of projection gives $v\in\cl{e[X]}$. Every set in the intersection in~\eqref{formula} contains $x$. For $y\ne x$, choose $W$ disjoint from a neighborhood of $y$. The resulting $P$ satisfies $y\notin\cl P$. This proves the formula on the image of $q$ and gives injectivity.

Since $X$ need not be compact, we prove closedness one coordinate at a time. Let $C$ be closed in $\Gamma$. For any $P\in\F$ take a compact set $D$ containing $P$. Since $D$ is closed, \eqref{bits} gives
\[
             q[C]\cap H_P=q[C\cap p^{-1}(D)]\cap H_P.
\]
The set $q[C\cap p^{-1}(D)]$ is compact, hence closed in $S$. Thus $q[C]\cap H_P$ is closed in $H_P$ for every $P$. Since the $H_P$ form an open cover of $S$, the map $q$ is closed. Its image contains the dense set $e[X]$, so it is onto. The continuous closed bijection $q$ is a homeomorphism.
\end{proof}

\begin{proposition}\label{patch}
Each $H_P$ is compact and metrizable. The space $\Gamma$ is zero-dimensional, locally compact and locally metrizable. Every compact subset of $\Gamma$ lies in a single compact metrizable clopen set.
\end{proposition}
\begin{proof}
For $R,T\in\F$ with $R\cap P=T\cap P$, every $v\in e[X]$ satisfies
\[
                       v(P)=1\ \Longrightarrow\ v(R)=v(T).
\]
This condition is closed in the cube, so it holds on $\cl{e[X]}$. By Lemma~\ref{atlas}(i), $P$ lies in a compact set $D$. Restricting the traces on $D$ to $P$ gives at most countably many by (iii). Pick one coordinate for each distinct trace. Projection onto those coordinates separates points of $H_P$. The clopen set $H_P$ in $\cl{e[X]}$ is compact, so this projection embeds it in a countable product of two-point spaces.

The sets $H_P$ cover $S$, which has a clopen base as a subspace of the cube. Transfer these properties to $\Gamma$ by Proposition~\ref{decode}. Finally, for a compact $C\subseteq\Gamma$ choose a compact neighborhood $K$ of $p[C]$ in $X$ and use Lemma~\ref{atlas}(ii) to find $P\in\F$ containing $K$. By~\eqref{bits}, $C\subseteq q^{-1}(H_P)$.
\end{proof}

\Hd{The zero vector.}
If $X$ is compact, then $X\in\F$ by Lemma~\ref{atlas}(ii). Hence the corresponding bit is always $1$ and $\zero\notin\cl{e[X]}$. If $X$ is noncompact, no finite union of members of $\F$ covers $X$ by (i). Every basic neighborhood of $\zero$ therefore meets $e[X]$. Thus $\cl{e[X]}=S\cup\{\zero\}$ is a compact Hausdorff space with $S$ dense, hence the one-point compactification of $S$.

\newpage
\section{Extending the family across an open set}\label{extension}

We prove Lemma~\ref{atlas} following \ak.\refn{7} The union of countable bases from overlapping charts can induce uncountably many traces on one compact set. We extend the family one open set at a time, preserving all previous trace families.

\Hd{The order of extension.}
Consider pairs $(U,\F)$ with $U$ open in $X$ and $\F$ satisfying Lemma~\ref{atlas} on $U$. In particular, every member of $\F$ lies in a compact subset of $U$. Say that $(U',\F')$ extends $(U,\F)$ if $U\subseteq U'$, $\F\subseteq\F'$ and
\begin{equation}\label{preserve}
                   \F'\tr C=\F\tr C
                 \qquad\text{for every compact } C\subseteq U .
\end{equation}
Start with $(\varnothing,\{\varnothing\})$. A nonempty chain has an upper bound obtained by taking both unions. Indeed, any compact subset of the union of the domains already lies in one of them. There we can apply (ii), and~\eqref{preserve} ensures that the compact set acquires no new traces in the union. The other conditions follow directly from the chain property. Choose a maximal pair $(U,\F)$ by Zorn's lemma.

Each point of $X$ has a second countable open neighborhood. Take the interior of a compact neighborhood contained in a metrizable open set. It suffices to show that we can extend $(U,\F)$ to $U\cup V$ for every second countable open set $V$.

\Hd{Interpolation on the overlap.}
The overlap $U\cap V$ is locally compact and second countable. It has a compact exhaustion
\[
 E_0=E_1=\varnothing,\qquad E_n\subseteq\intr E_{n+1},\qquad
 U\cap V=\bigcup_{n\ge0}\intr E_n .
\]
For instance, cover the overlap by countably many open sets with compact closures in the overlap. Starting with $E_2$, take at each step a compact neighborhood in the overlap of the previous compact set together with the next closure. If the overlap is empty, take every $E_n$ empty.

Suppose $K\subseteq W$, where $K$ is compact, $W$ is open and $\cl W$ is a compact subset of $V$. Using (ii) in $U$, choose $P_n\in\F$ for $n\ge0$ so that
\begin{equation}\label{shells}
 (K\cap E_{n+2})\setminus\intr E_{n+1}
        \ \subseteq\ P_n\ \subseteq\ (W\cap U)\setminus E_n .
\end{equation}
The left side is compact and lies in the open set on the right because $E_n\subseteq\intr E_{n+1}$. Put
\[
             P=(K\setminus U)\cup\bigcup_{n\ge0}P_n .
\]
For $x\in K\cap U$, let $j$ be the least index with $x\in E_j$. Then $j\ge2$ and $x\in P_{j-2}$. Thus $K\subseteq P\subseteq W$.

For compact $C\subseteq U$, the set $C\cap\cl W$ is a compact subset of $U\cap V$. It lies in some $E_N$. By~\eqref{shells}, $P_n$ misses $C$ for all $n\ge N$. Consequently
\[
           C\cap P=C\cap\bigcup_{n<N}P_n .
\]
The finite union on the right belongs to $\F$. This is why an infinite union on the overlap adds no trace on $C$.

\Hd{Extending to the whole of $V$.}
Choose a countable base for $V$ consisting of open sets whose closures are compact subsets of $V$. For each pair $B,W$ of basic sets with $\cl B\subseteq W$, carry out the construction with $K=\cl B$. Adjoin the resulting countably many sets to $\F$ and close under finite unions to obtain $\F'$. Every member has compact closure in $U\cup V$, and the preceding calculation gives~\eqref{preserve}.

Let $L\subseteq U\cup V$ be compact and let $O$ be an open set containing $L$. Cover $L\setminus U$ by finitely many basic sets $B$ as above with $\cl B\subseteq W\subseteq O\cap V$. Such pairs exist by regularity. The union $Q$ of the corresponding new sets satisfies $L\setminus U\subseteq\intr Q$ and $Q\subseteq O$. Apply (ii) in $U$ to the compact remainder $L\setminus\intr Q$ and the open set $O\cap U$. The union of the resulting set with $Q$ proves (ii) on $U\cup V$.

It remains to count the traces of \emph{old} members on $L$, which may meet both $U\setminus V$ and $V\setminus U$. Fix a compact $D\subseteq U$ with $L\setminus V\subseteq\intr D$. Given $P\in\F$, choose a compact $C\subseteq U$ containing $P$. The compact set $(L\cap C)\setminus\intr D$ lies in the overlap, hence in some $E_n$. Therefore
\[
                 L\cap P=L\cap\bigl((D\cup E_n)\cap P\bigr).
\]
While $n$ can depend on $P$, the set $D$ is fixed. For each $n$ the old family has countably many traces on the compact set $D\cup E_n\subseteq U$. The union over $n$ is countable. Adjoining countably many new sets and closing under finite unions preserves countability. This gives (iii). Maximality now forces $U=X$, proving Lemma~\ref{atlas}.\hfill$\square$

\section{Irreducibility, cardinality and weight}\label{finish}

\begin{proof}[Proof of Theorem~\ref{main}]
First suppose $|X|<\cc$. Then $X$ already has a clopen base. Indeed, given an open set $U$ containing $x$, complete regularity gives a continuous $g:X\to[0,1]$ with $g(x)=0$ and $g=1$ off $U$. Choose $t\in(0,1)\setminus g[X]$. Then $g^{-1}([0,t))$ is clopen, contains $x$ and lies in $U$. The identity map works in this case, including for finite spaces.

Suppose $|X|\ge\cc$. Take the perfect surjection $p:\Gamma\to X$ of Section~\ref{codes}. Among closed subsets of $\Gamma$ mapping onto $X$, choose a minimal one $Y$. Such a choice is possible by Zorn's lemma. For each $x\in X$ the members of any nonempty chain meet the compact fiber over $x$ in nested nonempty closed sets, so their intersection still maps onto $X$. The restriction $f=p|_Y$ is perfect and irreducible. By Proposition~\ref{patch}, $Y$ is zero-dimensional, locally compact and locally metrizable.

\emph{Cardinality.}
Every compact subset of $Y$ is metrizable by Proposition~\ref{patch}. In particular, each fiber has at most $\cc$ points, since the members of a countable base separate its points. Hence
\[
                    |X|\le |Y|\le |X|\cdot\cc=|X|.
\]

\emph{Weight.}
Let $\B$ be a base for $Y$ of size $w(Y)$. For a finite subfamily $\mathcal E\subseteq\B$, the set
\[
              U_{\mathcal E}=X\setminus f\Bigl[Y\setminus\bigcup\mathcal E\Bigr]
\]
is open because $f$ is closed. It consists of the points whose entire fibers lie in $\bigcup\mathcal E$. If $x\in U$ and $U$ is open, cover the compact fiber over $x$ by finitely many members of $\B$ contained in $f^{-1}(U)$. Then $x\in U_{\mathcal E}\subseteq U$. These sets form a base, giving $w(X)\le w(Y)$ since $\B$ is infinite.

\pagebreak
For the reverse inequality take a base of size $w(X)$ for $X$. Local compactness ensures that its members with compact closure cover $X$. For each such member $U$, the open set $f^{-1}(U)$ lies in the compact metrizable space $f^{-1}(\cl U)$ and has a countable base. Combining these bases gives $w(Y)\le w(X)\cdot\aleph_0=w(X)$.

\emph{Boundedness.}
If $X$ is $\omega$-bounded and $A\subseteq Y$ is countable, then $\cl{f[A]}$ is compact. The set $\cl A$ is a closed subset of the compact set $f^{-1}(\cl{f[A]})$, so it is compact as well.
\end{proof}

\section{The \texorpdfstring{$\omega$}{omega}-bounded case}\label{bounded}

The extra hypothesis of $\omega$-boundedness in the second part of Nyikos's question supplies local compactness. We give the argument,\refn{7} taking care to use only the Hausdorff separation axiom at the outset.

\begin{corollary}\label{omega}
Every locally metrizable $\omega$-bounded space $X$ admits a map with all the properties in Theorem~\ref{main}. In particular, for each infinite cardinal $\kappa$, the existence of a locally metrizable $\omega$-bounded space of weight $\kappa$ is unchanged by requiring a clopen base.
\end{corollary}
\begin{proof}
Fix $x\in X$, a metrizable open neighborhood $U$ of $x$ and a decreasing countable open neighborhood base $(B_n)$ at $x$. If no $\cl{B_n}$ lies in $U$, take $x_n\in\cl{B_n}\setminus U$. The range of this sequence has compact closure. Its nested tail closures therefore have a common point $y$ outside $U$. Choose disjoint open neighborhoods $V$ and $W$ of $x$ and $y$, respectively. Eventually $B_n\subseteq V$, so $\cl{B_n}$ misses $W$, a contradiction.

Thus some $\cl{B_n}$ is metrizable and $\omega$-bounded. The range of every sequence in it has compact closure, so every sequence has a convergent subsequence. In a metric space this implies compactness. Hence $X$ is locally compact and Theorem~\ref{main} applies.
\end{proof}

Now let $X$ be locally metrizable and $\omega$-bounded of infinite weight $\kappa$. The space $Y$ in Corollary~\ref{omega} has a clopen base and the same weight. Applying Nyikos's \chapter{Theorem~3.2}\refn{6} to $Y$ gives a cofinal Kurepa family of cardinality $\kappa$. This recovers the implication needed for Problem~461 while retaining a perfect map onto $X$.

\pdfbookmark[1]{Formalization}{formal}
\Hd{Formalization.}
The \href{\repo}{Lean~4 development} builds on two Goldbach proofs.\refn{7}\refn{8} The table links each result to its original source and any additional formal statements. Theorem~\ref{main} and Corollary~\ref{omega} include finite weights. Formula~\eqref{formula} is stated for every $v\in S$. In Lean~4.36.0, the \href{\rev/Audit.lean}{31 audited declarations} use only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The example in Section~\ref{example}, the motivation for Lemma~\ref{atlas} and the one-point compactification argument are given on paper.

\begin{center}
\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Result & Goldbach proofs & Supplement \\
\midrule
Theorem~\ref{main} & \lean{103}{Minimality}, \lean{415}{original theorem} & \supp{\mainrev}{Main}{32}{All weights} \\
Lemma~\ref{atlas} & \atlas{291}{Atlas}, \atlas{412}{shells}, \atlas{472}{traces}, \atlas{606}{Zorn} & --- \\
Proposition~\ref{decode} & \lean{155}{Graph}, \lean{168}{perfectness}, \lean{221}{injectivity} & \supp{\firstrev}{Codes}{65}{Homeomorphism}, \stated{18}{formula~(\ref*{formula})} \\
Proposition~\ref{patch} & \atlas{94}{Patches}, \lean{208}{positive bit}, \lean{242}{compacta} & \stated{31}{Single clopen patch} \\
Zero vector & \atlas{33}{Nonzero codes} & \stated{43}{Compactness criterion} \\
Corollary~\ref{omega} & \atlas{675}{Local compactness} & \stated{73}{All weights}, \supp{\firstrev}{Consequences}{25}{equivalence} \\
\bottomrule
\end{tabular*}
\end{center}

\newpage
\Hd{Acknowledgments.}
I thank \ak\ for making the proof of Problem~461 available and \gold\ for providing a platform for research and formal verification.

\Hd{Use of AI.}
OpenAI Codex assisted with the mathematical research, the Lean formalization and the preparation of this manuscript.

\pdfbookmark[1]{References}{references}

\end{document}